\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[paperwidth=170mm,paperheight=240mm,left=22mm,right=22mm,top=23mm,bottom=23mm,headheight=16pt,headsep=5mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,xcolor,fancyhdr,booktabs}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{23,47,78}
\definecolor{teal}{RGB}{0,93,91}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,pdftitle={Joint normality after algebraic dilation of sparse random digits},pdfauthor={David Ganz},pdfsubject={Uniform distribution, random digits and discrepancy},pdfcreator={LaTeX}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ord}{\mathcal O}
\newcommand{\calF}{\mathcal F}
\newcommand{\ee}{\mathrm e}

\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\dd}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\jump}{\mathcal J}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Joint normality after algebraic\\[4pt]
dilation of sparse random digits\par}
\vspace{9pt}
{\large David Ganz\par}
\end{center}
\begin{abstract}
Let $X$ have independent digits taking values zero and one in base $b$. Suppose their variances are bounded below by a fixed inverse power of the logarithm of the position, up to a positive constant. Almost surely, for every real algebraic irrational $\alpha$, the number $\alpha X$ is absolutely normal. In fact its orbits in any finite list of distinct integer bases are jointly uniformly distributed, even when some bases are powers of others. We give almost sure bounds of order $M^{1/2+\eps}$ for each fixed nonzero Weyl mode and a power saving for star discrepancy.

The results extend to vectors and to small families of translations. For target bases multiplicatively independent of $b$, a uniform estimate for leading digits of real multiples of powers gives a near square-root discrepancy bound in the scalar case. For dependent bases we use the local step theorem of Moenius in the prime-field form proved also by Cai. A separate argument using ramification treats a class of multipliers with still smaller digit variances.
\end{abstract}

\section{One sparse input, many normal outputs}\label{intro}

Fix an integer $b\ge2$. At position $j\ge1$ write a one with probability $(\log(j+2))^{-10}$ and a zero otherwise, independently from position to position. Read the resulting string after the radix point in base $b$, obtaining a random number $X$. With probability one the digit zero has frequency one. Yet, with the same probability, $\sqrt2 X$ is normal to base $b$. In particular a word containing a one can be absent from a set of starting positions of density one in the original expansion, and occur with its full expected frequency after multiplication.

The contrast persists if we look at several positions at different speeds. Read a binary word in $\sqrt2 X$ starting at position $n+1$, a second one starting at position $2n+1$, and a decimal word in $\sqrt3 X$ starting at position $n+1$. For fixed words of lengths $u,v,w$ respectively the limiting frequency of the three observations together is
\[
                         2^{-u-v}10^{-w}.
\]
This assertion follows from a single distribution theorem. The second binary observation is obtained by using base four for the orbit and a binary interval for its test. Averages are over the common time $n$. No independence is postulated between the numbers being examined.

\subsection{The model}

Throughout, let
\begin{equation}\label{source}
 X=\sum_{j\ge1}\xi_j b^{-j},\qquad
 \PP(\xi_j=1)=p_j,\quad \PP(\xi_j=0)=1-p_j,
\end{equation}
where the $\xi_j$ are independent and $0\le p_j\le1$. Write $v_j=p_j(1-p_j)$. The principal hypothesis is that for some $B\ge0$ and $a_0>0$ we have
\begin{equation}\label{logvar}
                v_j\ge a_0(\log(j+2))^{-B}
                    \quad\text{for all sufficiently large }j.
\end{equation}
There is no regularity assumption on the order in which the biases occur. All unqualified logarithms are natural.

Choose integers $2\le c_1<\cdots<c_s$ and a vector $\alpha=(\alpha_1,\ldots,\alpha_d)\in\R^d$. For $y\in\R^d$ define
\begin{equation}\label{orbit}
 Z_n(y)=\big(\{c_i^n(\alpha_j X+y_j)\}\big)_{i,j}
       \in[0,1)^{sd},\qquad n\ge0.
\end{equation}
Braces denote the fractional part, also for negative arguments. Identify the unit interval with $\T=\R/\Z$ when discussing continuous functions. Write $\ee(t)=\exp(2\pi\mathrm i t)$ and $\dd{t}$ for distance to the nearest integer. With $h\in\Z^{s\times d}$ put
\[
 S_M(h,y)=\sum_{0\le n<M}\ee(h\cdot Z_n(y)),\qquad
 |h|_\infty=\max_{i,j}|h_{ij}|.
\]
For a half-open box $I\subset[0,1)^{sd}$ let
\[
 \mu_{M,y}(I)=\frac1M\#\{0\le n<M: Z_n(y)\in I\}.
\]
The star discrepancy is
\[
 D_M^*(y)=\sup_{t\in[0,1]^{sd}}
  \left|\mu_{M,y}([0,t))-\prod_{\ell=1}^{sd} t_\ell\right|,
\]
where $[0,t)$ denotes the product of the half-open intervals. Any such estimate applies to general boxes at a cost of at most $2^{sd}$ by inclusion and exclusion.

For a nonempty bounded set $Y\subset\R^d$ let $\mathcal N(Y,r)$ be the least number of closed balls in the maximum norm of radius $r$ needed to cover $Y$. We allow all $Y$ satisfying, for some $0\le\kappa<1$,
\begin{equation}\label{net}
 \log\mathcal N(Y,r)\ll (\log(1/r))^\kappa
                      \qquad(r\downarrow0).
\end{equation}
A finite set works with $\kappa=0$. Every supremum over $Y$ of the continuous functions used for the probability estimates can equivalently be taken over a countable dense subset. The discrepancy conclusions will hold pointwise for every $y$ on the same measurable event.

\begin{theorem}[Algebraic multipliers]\label{main}
Assume \eqref{logvar} and \eqref{net}. Suppose the $\alpha_j$ are real algebraic numbers and
\[
                1,\alpha_1,\ldots,\alpha_d
                       \quad\text{are independent over }\Q .
\]
For the bases and set $Y$ fixed above, both conclusions hold with probability one.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every nonzero $h\in\Z^{s\times d}$ and every $\eps>0$,
\begin{equation}\label{fixedweyl}
          \sup_{y\in Y}|S_M(h,y)|
                   \ll_{h,\eps} M^{(1+\kappa)/2+\eps}.
\end{equation}
\item For some deterministic $\sigma>0$,
\begin{equation}\label{mainD}
               \sup_{y\in Y}D_M^*(y)\ll M^{-\sigma}.
\end{equation}
\end{enumerate}
The constants in the almost sure bounds may depend on the sample and all fixed data. In the scalar case let $g=[\Q(\alpha_1):\Q]$ and let $\rho$ be the proportion of elements of the Galois group of the normal closure that fix no conjugate of $\alpha_1$. One possible choice is
\[
 A=\ceil B+6,\qquad
 \sigma=\frac{(1-\kappa)\rho}{32000(A+1)g!}.
\]
\end{theorem}

The discrepancy conclusion requires control for a growing set of modes. A separate height argument supplies that control. The displayed value of $\sigma$ records slack in several inequalities. We make no claim of an optimal exponent or an effective threshold for the almost sure assertion.

\begin{cor}\label{simul}
Under \eqref{logvar}, almost surely every real algebraic irrational $\alpha$ gives a number $\alpha X$ normal to every integer base. The joint conclusions of Theorem~\ref{main} hold simultaneously for every finite list of distinct bases and every admissible algebraic vector, with $Y=\{0\}$. For each dimension one may also prescribe in advance a countable collection of translation families satisfying \eqref{net}.
\end{cor}

\begin{proof}
The algebraic numbers, finite lists of bases and the prescribed families require only countably many intersections of events of probability one. For the normality assertion, a fixed word of length $k$ in base $c$ with numerical value $a$ is read at time $n$ precisely when the fractional part of $c^n\alpha X$ belongs to $[a/c^k,(a+1)/c^k)$. Use the convention of trailing zeroes for terminating expansions. The limiting frequency is $c^{-k}$.
\end{proof}

The probability is over the input $X$. Even taking $y=\alpha$ proves an assertion about $\alpha(1+X)$, with no assertion that $\alpha$ itself is normal. Similarly a theorem uniform over a prescribed small set of translations cannot be made simultaneous over all translations. In one coordinate one could otherwise choose $y=-\alpha X$.

\subsection{Independent target bases}

Write $c\perp b$ if $\log_b c\notin\Q$. This is a condition about powers, allowing common prime divisors. For example $12\perp6$.

\begin{theorem}[Real multipliers]\label{indep}
Suppose $c_i\perp b$ for all $i$, and that the real numbers $\alpha_1,\ldots,\alpha_d$ are linearly independent over $\Q$. Assume \eqref{net}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under \eqref{logvar}, \eqref{fixedweyl} holds almost surely. In the scalar case, for each fixed $J>0$ it holds uniformly for $0<|h|_\infty\le M^J$, with implicit constant depending on $J$ instead of $h$. In particular
\begin{equation}\label{indepD}
      \sup_{y\in Y}D_M^*(y)\ll_\eps M^{-(1-\kappa)/2+\eps}
             \qquad(d=1).
\end{equation}
\item Fix $0<\eta<1$ and let $D=D(b,\eta)$ be the exponent of Theorem~\ref{leading}. Suppose that for some $\theta\ge0$,
\begin{equation}\label{powvar}
 v_j\gg j^{-\theta}\ \text{eventually},\qquad
 \chi=\eta+D\theta,\qquad \chi+\kappa<1.
\end{equation}
The same assertions hold with an extra factor $M^{\chi/2}$ on the right of \eqref{fixedweyl} and \eqref{indepD}.
\end{enumerate}
Both uniform statements for $d=1$ hold also for vectors satisfying
\begin{equation}\label{finType}
   |\ell\cdot\alpha|\gg (2+|\ell|_\infty)^{-C}
             \quad(0\ne\ell\in\Z^d)
\end{equation}
for some $C>0$. For arbitrary admissible real vectors the fixed-mode estimates imply joint uniform distribution.
\end{theorem}

Here the vector is fixed before the sample is drawn. The theorem permits $\alpha_1=1$ when $d=1$. Combined with Corollary~\ref{simul}, it gives a simultaneous comparison of the original number and many of its dilates. We return to the effect of a rational row relation in Section~\ref{effects}.

\subsection{Organization and dependencies}

In Section~\ref{conditioning} we locate the digits used by a mode. The last nonzero row selects the largest relevant exponential rate. If its base is independent of $b$, the significant positions move with $n$. Section~\ref{independentproof} counts times for which a leading window has too few such positions. If the base is dependent, the same finite collection of coefficients recurs, and the question concerns long prefixes of their expansions.

Section~\ref{fixedarith} introduces the latter problem. Sections~\ref{steps}--\ref{vector} establish the arithmetic estimate required for discrepancy. The only recent theorem used as an input to these sections is the local step theorem of Moenius \cite[Theorem 2.1]{Moe} in the form of Cai \cite[Theorem 1.3]{Cai}. We give the reduction to this preprint result, including the dependence on the period, the characteristic and the multiplier. The proof of Theorem~\ref{indep} is independent of that input.

Sections~\ref{conc} and \ref{assembly} combine the two estimates with a probability argument. Section~\ref{disc} proves the discrepancy bounds. Sections~\ref{ram} and \ref{ramapp} treat a class of algebraic multipliers without the local step theorem and allow substantially smaller digit variances. Sections~\ref{effects} and \ref{examples} give consequences, explicit examples and restrictions on possible generalizations.

\begingroup
\small
\tableofcontents
\endgroup

\section{Comparison with earlier results}\label{related}

\subsection{What varies in the probability law}

An early line of work beginning with Cassels \cite{Cassels} and Schmidt \cite{Schmidt} asks how a restriction on one expansion influences normality in another base. A representative example is to choose each digit independently and uniformly in a fixed proper initial segment of a digit alphabet. Schmidt's argument gives normality in a multiplicatively independent base for typical such inputs. The relation between the two bases must be considered explicitly. The set of numbers normal in one and failing simple normality in another can have the cardinality of the continuum when the bases are independent \cite{Schmidt}. Becher and Slaman \cite{BS} study how sets of normal bases can be prescribed, including control of discrepancy.

The stationary theory allows very general dependence between successive symbols. Feldman and Smorodinsky \cite{FS} treat independent-process methods beyond the special uniform digit law. Host's theorem \cite{Host} concerns ergodic invariant measures of positive entropy for coprime bases. Hochman and Shmerkin \cite[Theorems 1.1 and 1.4]{HS} obtain pointwise normality from scaling properties of measures and give applications to regular iterated function systems. Algom, Baker and Shmerkin \cite[Theorem 1.1]{ABS} prove a result for non-atomic self-similar measures and smooth changes of coordinate under an independence condition on one contraction. See also Algom \cite{Survey} for the role of Fourier decay in this subject.

Our law is a product measure on digit strings, but it can fail invariance under the shift. When $p_j\to0$, the base-$b$ orbit of $X$ itself has limiting distribution concentrated at zero on the circle. The law then has a full-measure set of Hausdorff dimension zero, as we verify in Section~\ref{effects}. Positive entropy of an invariant generating measure is unavailable in this example.

There are several distinct conclusions one can ask for in the low-entropy regime. Hochman \cite{Hoch} proves density in a multiplicatively independent base for typical points of a non-atomic zero-entropy invariant measure. Becher and Lew Deveali \cite[Theorem 3]{BL} prove normality in odd bases for measures on certain sparse binary Cantor sets. There the positions at which one is permitted are prescribed in advance and can themselves have zero density. Becher, Bugeaud and Lew Deveali \cite[Theorem 1]{BBL} produce uncountably many numbers with zero entropy in one base and normality in all multiplicatively independent integer bases. Their construction also controls the number of different words that can occur.

The hypotheses on the locations are quite different here. Each sufficiently late digit has positive variance, even in our sparsest examples. Indeed every finite binary word occurs almost surely under \eqref{logvar}, despite the possible zero density of ones. We give the elementary argument in Section~\ref{effects}. Thus sparsity of the realized digits alone gives no useful upper bound on the number of distinct words.

\subsection{The multiplier and the target bases}

Dayan, Ganguly and Weiss \cite[Theorem 4 and Corollary 5]{DGW} obtain normality for irrational dilates of self-similar sets with stationary Bernoulli measures, including normality in the defining base. Their irrational dilation of the middle-thirds Cantor set is especially close to the scalar question here. To see the correspondence take $b=3$ and $p_j=p$ with $0<p<1$. Then $2X$ has Cantor digits zero and two. Multiplication by $\alpha/2$ and translation place the law of $\alpha X+y$ in their setting for any irrational $\alpha$. In this stationary example the earlier theorem allows a wider class of multipliers. In Section~\ref{examples} we exhibit an irrational for which the corresponding conclusion fails under a varying bias satisfying \eqref{logvar}.

Manai \cite[Theorem 1.1]{Manai} studies the same independent binary input with varying probabilities and proves absolute normality of polynomial images of degree $k\ge2$ with the variance bounded below by $j^{-(k-1)/k}$ times a suitable logarithmic factor. The degree condition matters. For a linear phase there is no interaction of fresh digits of the type present in a higher degree polynomial. Instead each digit contributes a single Fourier factor whose size is governed by an arithmetic distance. A rational multiplier can force these distances to vanish for every early digit of a suitable mode.

Equidistribution of several coordinates at the same time requires an additional argument, even if all single-coordinate conclusions are known. In a stationary positive-dimensional setting Algom \cite[Theorem 1.1(2)]{Algom} proves joint equidistribution of the two orbits for $m>n>1$ when both bases are independent of the source. In particular $m$ and $n$ need not be independent of one another. Our use of a largest active base likewise needs only strict ordering of the target bases. In exchange for the product hypothesis on the input, the argument handles arbitrary finite lists, several multipliers, common time, and quantitative bounds. The algebraic case includes lists containing the source base.

\subsection{Two arithmetic scales}

The main distinction in the proof is between the beginning of the expansion of a moving mantissa and a long prefix of the expansion of a fixed number. For the former, Davis \cite{Davis1,Davis2} studies the changes of digits in integer powers and counts exceptional exponents via low residues. In the setting of whole integer powers the reciprocal estimate of \cite{Davis2} has particularly good dependence on the threshold. We use the reduction that removes trailing powers of the base. Our subsequent argument isolates clusters of signed digits at the leading end, allowing arbitrary real multipliers, arbitrary intervals of exponents, and a prescribed observation length independent of the magnitude.

For the fixed number, Bugeaud and Evertse \cite[Theorem 3.1]{BE} obtain a lower bound of order $(\log N)^{3/2}/\sqrt{\log\log N}$ for the number of adjacent digit changes of a fixed algebraic irrational. Distinguish such changes from nonzero digits, for which a long run of a single nonzero digit can give a large count. The problem of many nonzero binary digits is treated, for instance, by Bailey, Borwein, Crandall and Pomerance \cite{BBCP}. For the Fourier factors here it is the distance from integers that matters. A long run near either end of the digit alphabet can be ineffective.

Moenius \cite{Moe} gives a bound exceeding every fixed power of $\log N$ for changes and for mismatches under polylogarithmic shifts. Cai \cite{Cai} enlarges the range of shifts to a power of $N$. The uniform discrepancy argument below requires arbitrary small integer multipliers and signed coefficients of polynomial size. We use the local theorem underlying those papers and adapt their reductions, with explicit valuation and degree bounds. We do not require an effective estimate on the thresholds in the local theorem.

\section{Conditioning at the largest active base}\label{conditioning}

It is useful to separate the probability estimate from the problem of finding useful Fourier factors. The only properties of a mode needed at this stage are its size and a lower bound on its leading coefficient.

\subsection{A deterministic decomposition}

Work on a dyadic block of times
\[
                  I_N=[N,2N)\cap\Z,\qquad N=2^m .
\]
Consider a nonzero integer array $h$. Let $i_*$ be the largest index whose row $h_{i_*}$ is nonzero. Write
\[
 c=c_{i_*},\quad z=h_{i_*}\cdot\alpha,\quad
 R_n=\sum_{i<i_*}c_i^n (h_i\cdot\alpha),\quad
 b_n(y)=\sum_i c_i^n (h_i\cdot y).
\]
Then the phase modulo one has the form
\begin{equation}\label{phase}
                   (zc^n+R_n)X+b_n(y).
\end{equation}
The coefficient $z$ cannot vanish when the entries of $\alpha$ are independent over $\Q$. For fixed modes we need no quantitative independence. For growing modes we assume in this section that, with a fixed $C>0$,
\begin{equation}\label{mode}
         |h|_\infty\le N^C,\qquad
               N^{-C}\le |z|\le N^C .
\end{equation}
Increasing $C$ absorbs constants. The condition holds eventually for a fixed nonzero mode and fixed independent coordinates. It holds uniformly through any fixed polynomial height for vectors satisfying \eqref{finType}.

Choose $a>0$ so that $|R_n|\ll c^n\exp(-aN)$ for $n\in I_N$. Such an $a$ exists uniformly under \eqref{mode} by the strict inequalities between consecutive bases. With a single active row take $R_n=0$.

The integer $k_n$ will specify the central digit of an interval. We need
\begin{equation}\label{centering}
                      k_n=n\log_b c+O(\log N).
\end{equation}
There are two choices.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $c\perp b$, take $k_n=\floor{\log_b(|z|c^n)}$. This puts $|z|c^n b^{-k_n}$ in $[1,b)$.
\item For $c\not\perp b$, fix positive integers $P,Q$ with $c^Q=b^P$. On the times $n=Qm+r$, $0\le r<Q$, take $k_n=Pm$. This gives $zc^n b^{-k_n}=c^r z$.
\end{enumerate}
The second choice is made on each residue class separately. In either choice, if $n'>n$ are in the same class, then
\begin{equation}\label{spaced}
       k_{n'}-k_n\ge (n'-n)\log_b c-1.
\end{equation}
There is just one class at this stage in case (a).

\subsection{A conditional Fourier estimate}

Let $\calF_j=\sigma(\xi_1,\ldots,\xi_j)$ with $\calF_0$ trivial. Write $X_m=\sum_{j=1}^m \xi_jb^{-j}$. Fix $J_N=\ceil{C_0\log N}$ with $C_0$ sufficiently large, depending only on the fixed data and the constants in \eqref{mode} and \eqref{centering}. Define
\[
 W_n(y)=\ee\big((zc^n+R_n)X_{k_n+J_N}+b_n(y)\big).
\]
The deterministic bound $0\le X-X_m\le b^{-m}/(b-1)$ and $|\ee(u)-\ee(v)|\le2\pi|u-v|$ imply
\begin{equation}\label{trunc}
            |\ee(h\cdot Z_n(y))-W_n(y)|\ll N^{-10}.
\end{equation}
Indeed $|zc^n+R_n|b^{-k_n}$ is at most a fixed power of $N$ in both cases.

\begin{lemma}\label{cond}
There are $\delta>0$ and $a'>0$ such that for all sufficiently large $N$, all $n\in I_N$ and integers $1\le t\le\delta N$,
\begin{align}
 &\left|\E\big(W_n(y)\mid\calF_{k_n-t-1}\big)\right|\notag\\
 &\qquad\le
 \exp\left(-8\sum_{i=0}^t v_{k_n-i}
           \dd{zc^n b^{-k_n+i}}^2\right)
                 +O(\exp(-a'N)).\label{condbd}
\end{align}
The indices $k_n-i$ in the sum are comparable to $N$ uniformly in all these parameters.
\end{lemma}

\begin{proof}
Choose $\delta$ small enough that
\[
    \delta<\tfrac12\log_b2,\qquad
    \delta\log b<a/4.
\]
The index claim follows from \eqref{centering}. In the $R_n$ term replace $X_{k_n+J_N}$ by the already known $X_{k_n-t-1}$. This changes the exponential by at most a constant times
\[
     |R_n|b^{-k_n+t+1}\ll N^{O(1)}e^{-aN}b^{\delta N}
                           \ll e^{-aN/2}.
\]
The old digits may still contribute a large phase through $R_n$. This replacement retains that phase in a factor of modulus one.

The unrevealed digits contribute a product of independent factors. For $0\le p\le1$ and $u\in\R$,
\begin{align*}
 |1-p+p\ee(u)|^2
   &=1-4p(1-p)\sin^2(\pi u)\\
   &\le \exp\big(-16p(1-p)\dd{u}^2\big),
\end{align*}
since $|\sin(\pi u)|\ge2\dd{u}$. Take the square root and use only the factors with indices $k_n-t$ through $k_n$. All other factors have modulus at most one.
\end{proof}

\subsection{The required count}

Put $\omega_b=1/(2(b+1))$ and define
\[
 \begin{split}
 G_n(t)&=\#\{1\le i\le t:
                  \dd{zc^n b^{-k_n+i}}\ge\omega_b\},\\
 K_N&=
 \begin{cases}
 \ceil{(\log N)^{B+3}} &\text{under \eqref{logvar}},\\
 \ceil{N^\theta(\log N)^3}&\text{under \eqref{powvar}} .
 \end{cases}
 \end{split}
\]
We call a length $t$ successful for $n$ if $G_n(t)>K_N$. For such a length, \eqref{condbd} gives
\begin{equation}\label{smallmean}
        |\E(W_n(y)\mid\calF_{k_n-t-1})|\ll N^{-10}.
\end{equation}
In fact the weighted sum in \eqref{condbd} is then $\gg(\log N)^3$. We use a strict inequality in the definition to simplify the complementary counting problem.

A successful length need not be the same at all times. A long interval of digits decreases the conditional mean but makes it harder to add the centered exponentials. The cost of length $t$ for $m_t$ assigned times will be essentially $\sqrt{(t+\log N)m_t}$. In the independent case a bound on $m_t$ proportional to $N/t$ will offset most of this cost. This is why we seek an estimate in \emph{every} time interval of a prescribed length.

\section{Counting leading windows of real multiples}\label{independentproof}

Let $c\perp b$ and $z\in\R\setminus\{0\}$. For every integer $n$ put
\[
 \beta_n=|z|c^n b^{-\floor{\log_b(|z|c^n)}}\in[1,b),\quad
 F_n(L)=\#\{1\le i\le L:\dd{b^i\beta_n}\ge\omega_b\}.
\]
The normalization discards the radix position of $|z|c^n$. This permits negative times as well as negative $z$.

\begin{theorem}[Leading windows]\label{leading}
For $0<\eta<1$ there is $D=D(b,\eta)>0$ such that for every integer $L\ge2$, real $K\ge1$, and interval $J$ of $L$ consecutive integers,
\begin{equation}\label{leadbound}
            \#\{n\in J:F_n(L)\le K\}\ll_{b,c,\eta} L^\eta K^D.
\end{equation}
The constant is independent of $z$ and of the location of $J$.
\end{theorem}

The exponent $D$ can be large. For the logarithmic variance assumption its size does not affect the final exponent of $M$. An immediate quantitative consequence is that with $\eta_b=1/(4D(b,1/4))$, all but $O_{b,c}(L^{1/2})$ times in any such interval have more than $L^{\eta_b}$ significant positions.

\subsection{Reduction to a missing prime}

Write $v_p(a)$ for the exponent of $p$ in a nonzero integer $a$. Choose nonnegative $P$ and positive $Q$ with
\[
             \frac PQ=\min_{p\mid b}\frac{v_p(c)}{v_p(b)} .
\]
Then $a=c^Q/b^P$ is an integer and $a>1$ by independence. Some prime $p\mid b$ does not divide $a$. For each $0\le n_0<Q$ write $n=n_0+Qj$. The mantissa $\gamma_j=\beta_{n_0+Qj}$ is that of $|z|c^{n_0}a^j$, since a factor $b^{Pj}$ only shifts the radix. We shall work within this class. Set
\[
                \vartheta=\log_b a\ge\log_b2,\qquad y_j=j\vartheta.
\]
The use of $y_j$ in this section is local to the counting argument. It measures distance between times in units of base-$b$ positions.

For example, with $b=6$ and $c=12$ the minimum is one, giving $a=2$ and missing prime $3$. The new factor $a$ still has a common factor with $b$. To compare close groups of digits we need just one valuation which does not see multiplication by $a$.

\subsection{Sparse signed expansions}

Use nearest-integer rounding, always rounding half integers upward. Define
\[
 A_{j,i}=\floor{b^i\gamma_j+1/2},\qquad
 u_{j,0}=A_{j,0},\quad u_{j,i}=A_{j,i}-bA_{j,i-1}\quad(i\ge1).
\]
For each $i\ge0$ the partial sum through $i$ equals $b^{-i}A_{j,i}$. Thus
\[
 \gamma_j=\sum_{i\ge0}u_{j,i}b^{-i},\quad
 1\le u_{j,0}\le b,\quad
 |u_{j,i}|\le(b+1)/2<b\quad(i\ge1).
\]
Put $S_j=\{0\le i\le L:u_{j,i}\ne0\}$. If $u_{j,i}\ne0$ for $i\ge2$, then at least one of the two errors at $i-1$ and $i$ has modulus at least $1/(b+1)$. Otherwise their weighted difference would be an integer of modulus less than one. Consequently, for a time counted on the left of \eqref{leadbound},
\begin{equation}\label{digitsparse}
                      0\in S_j,\qquad |S_j|\le2K+2.
\end{equation}
Call these times exceptional. The two additional positions in \eqref{digitsparse} account for indices zero and one.

The next selection works on a single finite set $S$ of positions. It will allow us to compare two expansions by cutting through long intervals containing only zero digits.

\begin{lemma}[Selection of a position]\label{position}
Fix an integer $H\ge10^4$ and let $m$ be the largest integer with $H^m\le L/1000$. Suppose $m\ge1$ and $0\in S\subset\{0,\ldots,L\}$. Some $i\in S$ with $i\le L/4$ has the following property. For all but at most $\log_2|S|$ of the scales
\[
                           s=H^m,H^{m-1},\ldots,H
\]
there is no $v\in S$ with
\begin{equation}\label{annulus}
                         2000s/H\le |v-i|\le50s.
\end{equation}
\end{lemma}

\begin{proof}
Start a rooted tree at position zero. At each scale $s$, from a node at $w$, look for a point of $S$ at distance in $[1000s/H,100s]$. If one exists take two children, one at $w$ and the other at a chosen such point. If none exists take just one child at $w$.

After the step at scale $s$ all remaining moves together have length at most $100s/(H-1)$. Two paths which separate at this scale finish at different positions because
\[
                        1000s/H>200s/(H-1).
\]
The tree has at most $|S|$ leaves. The total possible travel along any path is at most $100H^m H/(H-1)< L/4$.

At each branching node choose the child with fewer descendant leaves, breaking ties arbitrarily. Each branch thus at least halves the available number of leaves. At an unbranched scale the final position is at distance at most $100s/(H-1)$ from the current one. If \eqref{annulus} held for any $v$, its distance from the current position would have fallen in $[1000s/H,100s]$. This contradicts the absence of branching.
\end{proof}

Choose a position $i_j$ in each $S_j$ by Lemma~\ref{position}. Say that the scale $s$ is good for $(y_j,i_j)$ when the exclusion in that lemma holds. It may fail at different scales for different pairs.

\subsection{Comparison at one good scale}

\begin{lemma}\label{cluster}
Suppose two selected pairs $(y_j,i_j)$ and $(y_{j+r},i_{j+r})$, $r\ge0$, lie in one axis-parallel half-open square of side $s$ and both are good at scale $s$. Then
\begin{equation}\label{clusterbd}
                   r\vartheta+|i_{j+r}-i_j|\ll_b s/H.
\end{equation}
In particular the implied constant can be chosen independently of $H$, $a$ and $\vartheta$.
\end{lemma}

\begin{proof}
Write $i=i_j$, $i'=i_{j+r}$, $\gamma=\gamma_j$, $\gamma'=\gamma_{j+r}$. Normalizing the two mantissas gives
\begin{equation}\label{delta}
 \gamma'=a^r b^{-\Delta}\gamma,\qquad
 \Delta=\floor{\log_b\gamma+r\vartheta},\qquad 0\le\Delta\le s.
\end{equation}
The last inequality follows from $0\le\log_b\gamma<1$, $r\vartheta<s$ and integrality of $s$.

For each expansion take all its nonzero digits at distances less than $2000s/H$ from the selected position. Write their contributions as $Vb^{-v}$, $V'b^{-v'}$, with $v,v'$ the last indices used. These groups are nonempty. For $v>0$, reduction of $V$ modulo $b$ gives the last nonzero digit, whose absolute value is less than $b$. For $v=0$ the initial digit is positive. Thus $V\ne0$, and likewise $V'\ne0$. A geometric sum using the maximum possible span gives
\begin{equation}\label{Vsize}
              0\le \log_b|V|,\ \log_b|V'|
                             \le 4000s/H+2 .
\end{equation}

We claim the exact equality
\begin{equation}\label{exact}
                    V'b^{-v'}=a^r b^{-\Delta}Vb^{-v}.
\end{equation}
For this, compare the expansions of the two sides of \eqref{delta}, keeping the shifted coefficients on the right unnormalized. On that side a digit initially at $w$ is now at $w+\Delta$ and has acquired a factor $a^r\le b^s$. In both expansions the selected groups are within $2s$ of $i$, since $|i-i'|\le s$ and $2000/H\le1/5$. Every other occupied position is at distance at least $49s$ from $i$. The exclusion \eqref{annulus} gives this up to index $L$ in the original expansions. For indices beyond $L$ it follows from $i\le L/4$ and $s\le L/1000$.

At each of the two integer cuts $\lambda=i-10s$ and $\lambda=i+10s$, truncate through $\lambda$ and multiply by $b^\lambda$. The truncated values are integers, including zero if the cut is negative. The next possible nonzero digit is at least $8s$ beyond the cut. Thus the distance from either integer to $b^\lambda\gamma'$ is at most
\[
              b^{s+1}\sum_{\ell\ge8s} b^{-\ell}<1/4 .
\]
The two integers coincide at each cut. Undoing the scalings and subtracting the equalities isolates the selected contributions and proves \eqref{exact}. This is the step which permits signed digits, arbitrary tails, and multipliers that are not rational.

Take first logarithms of absolute values and then valuations at the prime $p$ missing from $a$. Equation \eqref{exact} yields
\begin{align*}
 \log_b |V'|-\log_b |V| &= r\vartheta-\Delta+v'-v,\\
 \frac{v_p(V')-v_p(V)}{v_p(b)}&=-\Delta+v'-v .
\end{align*}
Both left sides are $O_b(s/H)$ by \eqref{Vsize}, $s/H\ge1$, and the bound $v_p(V)\le\log_p|V|$. Subtracting bounds $r\vartheta$. Now \eqref{delta} bounds $\Delta$ and the second identity bounds $|v'-v|$. Each selected position is within $2000s/H$ of its last index, proving \eqref{clusterbd}.
\end{proof}

\subsection{Counting nested squares}

\begin{proof}[Proof of Theorem~\ref{leading}]
Use grids anchored at the origin with half-open squares of side $H^m,H^{m-1},\ldots,1$. There are $O_{b,c,H}(1)$ top squares meeting the selected pairs. Indeed the time coordinates have extent at most $\vartheta L$ and the positions lie in $[0,L/4]$, while $H^m>L/(1000H)$. These bounds are independent of the location of the time interval. A unit square contains at most $1+1/\vartheta$ pairs by the spacing of the time coordinates.

Each square of side $s$ has $H^2$ children. All selected pairs in it that are good at this scale together meet at most $A_b$ of these children. To see this, take one good pair as reference and apply Lemma~\ref{cluster} to every other one. The two coordinate ranges are each bounded by a constant depending only on $b$ times the new side $s/H$. Thus $A_b$ may be fixed before the choice of $H$.

Fix a list of $h$ bad scales. A path through successive squares with precisely this list has at most $A_b^{m-h}H^{2h}$ possibilities per top square. From \eqref{digitsparse} and Lemma~\ref{position} we have $h\le\log_2(2K+2)$. Summing the bounds over the possible lists gives
\begin{align*}
 \sum_{h\le\log_2(2K+2)}
        \binom{m}{h}A_b^{m-h}H^{2h}
   &\le (1+A_b)^m H^{2\log_2(2K+2)}\\
   &\ll_H L^{\log_H(1+A_b)} K^{2\log_2 H}.
\end{align*}
Choose $H$ large enough in terms of $b,\eta$ that $\log_H(1+A_b)\le\eta$. We may take $D=2\log_2 H$. When $m<1$, $L<1000H$ and the trivial bound suffices. Summing over the $Q$ initial residue classes completes the proof.
\end{proof}

\subsection{Choosing lengths on a block}

For a mode of type (a) in Section~\ref{conditioning}, $F_n(t)=G_n(t)$. Try the lengths $2,4,8,\ldots$ up to $\delta N$, assigning each $n\in I_N$ to its first successful length. These assignments are deterministic. They depend on the mode but are independent of the sample and translation. Denote by $m_t$ the number assigned to $t$ and by $m_\infty$ the number for which every test fails.

\begin{cor}\label{counts}
For every $0<\eta<1$, with $D=D(b,\eta)$ as above,
\begin{equation}\label{mc}
         m_t\ll (N/t) K_N^D t^\eta,\qquad
         m_\infty\ll K_N^D N^\eta.
\end{equation}
\end{cor}

\begin{proof}
For $t>2$ any time assigned to $t$ failed at $t/2$. Cover $I_N$ by $O(N/t)$ intervals of $t/2$ consecutive integers and apply \eqref{leadbound} on each. For $t=2$ the trivial bound $m_t\le N$ suffices. The largest tested length is comparable to $N$, so failure there gives the second estimate.
\end{proof}

\section{A prefix problem for algebraic numbers}\label{fixedarith}

In case (b) of Section~\ref{conditioning} the distances relevant to $G_n(t)$ are
\[
                       \dd{b^i c^r z},\quad 1\le i\le t.
\]
The time no longer appears except through $r$. We require many positions at which this distance is bounded away from zero. Let
\begin{equation}\label{sig}
       L_b(w,T)=\#\{0\le i\le T:\dd{b^i w}\ge1/(b+1)\}.
\end{equation}
The use of index zero will cost at most one in the application.

\begin{prop}[Uniform prefix estimate]\label{scalar}
Let $x$ be an irrational real algebraic number of degree $g$ with $0<x<1$. Let $\rho$ be the fraction of elements of the Galois group of its splitting field that act without fixed points on its conjugates. For an integer $A\ge1$ put
\begin{equation}\label{nu}
                  \nu=\frac{\rho}{1000(A+1)g!}.
\end{equation}
Fix $C_1\ge1$, and for integer $T\ge2$ set
\[
               L=\ceil{C_1\log_b(2T)},\qquad R=T/L .
\]
For all sufficiently large $T$, every representation
\begin{equation}\label{signed}
       Dx=\sum_{i\ge0}u_i b^{-i},\quad
       1\le |D|\le T^\nu,\quad |u_i|\le b^L,\quad D,u_i\in\Z
\end{equation}
has more than $(\log R)^A$ nonzero $u_i$ at indices $1\le i\le T$. In particular
\begin{equation}\label{mult}
            L_b(Dx,T)>\tfrac12(\log R)^A
                   \quad(1\le |D|\le T^\nu,\ D\in\Z).
\end{equation}
\end{prop}

The support assertion permits cancellation in the signed representation. This flexibility will let us apply it to the coefficients of a polynomial in a power series.

To see the last assertion from the first, round $b^i Dx$ to a nearest integer $a_i$ and put $u_0=a_0$, $u_i=a_i-ba_{i-1}$ for $i>0$. Then $|u_0|\le |D|$ and $|u_i|\le (b+1)/2$ for $i>0$. The resulting representation follows by telescoping. As in Section~\ref{independentproof}, each nonzero $u_i$ with $i\ge1$ requires an index in $\{i-1,i\}$ counted by $L_b(Dx,T)$. Each counted index serves at most twice. This gives \eqref{mult}. The same proof works with $\{x\}$ in place of any real algebraic irrational $x$ because integer translation preserves $L_b(Dx,T)$ for integral $D$ as well as the action on the conjugates.

\subsection{Outline of the proof}

A sparse signed representation forces a polynomial relation among its partial sums to have a short exceptional set. The product for this relation is convolution of jumps, so a small number of occupied positions remains useful after multiplication. Reduction modulo a prime at which the minimal polynomial has no root gives the local obstruction. A complication is that the prime might divide $D$. Discarding every prime dividing $D$ could discard the whole range of small primes available to us.

Instead we allow some divisions by the prime. The cost of each division depends on the prime and the support bound. We first compute the budget and then use Chebotarev's theorem with a logarithmic weight to show that some eligible prime is affordable. This order of the estimates matters, since both the prime and its valuation can vary with $T$.

\section{Step functions and a short polynomial residual}\label{steps}

\subsection{Product and size}

Let $\mathcal A$ be a commutative ring with identity. Consider right-continuous step functions on $\R$, zero on the negative half-line and with finitely many jumps on bounded intervals. They take values in $\mathcal A$. Denote the indicator of $[u,\infty)$ by $e_u$ for $u\ge0$. A step $f$ has a unique expansion
\[
                    f=\sum_{u\ge0}(\Delta f)(u)e_u
\]
with locally finite support of the jumps $(\Delta f)(u)$. We count a nonzero value at zero as a jump. Extend $e_u\star e_v=e_{u+v}$ bilinearly. Equivalently,
\[
          (f\star g)(t)=\sum_{u+v\le t}(\Delta f)(u)(\Delta g)(v).
\]
Every sum is locally finite. The product is commutative, associative and has unit $e_0$. All polynomial evaluations in this algebra use $\star$, with powers denoted $f^{\star j}$ and $f^{\star0}=e_0$. In particular the constant term $a$ stands for $ae_0$. We use ordinary multiplication for scalar multiplication of a step. When we change selected values of a step this is a pointwise operation.

For $U>0$ put
\[
 \begin{aligned}
 \jump_U(f)&=\#\{0\le u<U:(\Delta f)(u)\ne0\},\\
 |f|_U&=|\{0\le t<U:f(t)\ne0\}|.
 \end{aligned}
\]
Here the second size uses Lebesgue measure. We use only subadditivity of this size and its invariance under multiplication by a nonzero scalar over an integral domain.

\begin{lemma}\label{stepest}
The following estimates hold for steps on $[0,U)$, with arbitrary extensions to the right.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\jump_U(f\star g)\le\jump_U(f)\jump_U(g)$ and $|f\star g|_U\le\jump_U(f)|g|_U$.
\item If $\jump_U(f),\jump_U(g)\le m$, $m\ge1$, and a polynomial $P$ has degree at most $d\ge1$, then
\begin{equation}\label{poly}
       |P(f)-P(g)|_U\le d^2 m^{d-1}|f-g|_U.
\end{equation}
\item Dilation $f(t)\mapsto f(ct)$, $c>0$, respects $\star$. Over $\F_p$ we have
\begin{equation}\label{frob}
                f^{\star p^i}(t)=f(t/p^i),\qquad i\ge0.
\end{equation}
In particular $\jump_U(f^{\star j})\le m^{s_p(j)}$ when $\jump_U(f)\le m$, $m\ge1$, and $s_p(j)$ is the sum of the base-$p$ digits of $j\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Jump locations of a product are sums of locations of the two factors. Also, expanding $f$ alone gives a sum of at most $\jump_U(f)$ translates of $g$ to the right on $[0,U)$. This proves (i). A difference of powers of exponent $j$ is the product of $f-g$ with the sum of $j$ products of $j-1$ factors, each equal to $f$ or $g$. Sum the resulting bounds over $1\le j\le d$ to get (ii). Rescaling all locations by the same factor respects addition. In characteristic $p$ raising the jump expansion to a $p$th power acts term by term, taking $e_u$ to $e_{pu}$ and fixing coefficients in $\F_p$. This gives \eqref{frob}, and expansion of the exponent $j$ in base $p$ proves the jump bound.
\end{proof}

For later use the same telescoping argument bounds the size of the difference of two products of $j$ steps by $j m^{j-1}V$ when each factor has at most $m$ jumps and each corresponding pair of factors differs on length at most $V$.

\subsection{The local theorem used}

We state the external input in full to specify its uniformity. The step formulation is due to Moenius \cite[Section 2]{Moe}. We use the prime-field case with integral dilation, also proved by Cai \cite[Theorem 1.3]{Cai}.

\begin{theorem}[Moenius, Cai]\label{local}
Fix integers $g\ge2$ and $a\ge1$. There are thresholds $p_0,k_0$, depending only on $g,a$, with the following property. Let $p\ge p_0$ be prime, $k\ge k_0$ be an integer, and $q\ge4$ be any integer. Suppose $P\in\F_p[X]$ is monic of degree $g$ with no root in $\F_p$. Let $f$ on $(0,\infty)$ be a right-continuous $\F_p$-valued step with $f(qt)=f(t)$ and finitely many jumps in $[1,q)$. Count the jump at $1$ if the left limit from the preceding period differs. Form $F_*$ by setting $f$ equal to zero below $q^{-100k}$, including all nonpositive arguments. Then
\[
        |P(F_*)|_{q^4}\le q^{-50k}
        \quad\Longrightarrow\quad
        \#\{\text{jumps of }f\text{ in }[1,q)\}>k^a .
\]
\end{theorem}

In Moenius's Theorem~2.1 the period can be real, and the characteristic condition is stated for more general fields. Here the dilation will be $q=p^{g!}$ with $p$ slowly growing. We need the thresholds to be independent of $q$ and of the particular rootless polynomial. Both statements cited above have this order of quantifiers. The argument below uses no numerical information about $p_0$ or $k_0$.

\subsection{An integer carry estimate}

We give a bound with no extra logarithm in the prefix length. This is useful later for a power estimate in the ramified case.

\begin{lemma}\label{carry}
Let $F\in\Z[X]$ be fixed of degree $g\ge2$, and let $F_D(X)=D^g F(X/D)$, with $D\in\Z\setminus\{0\}$. Suppose $T,L\ge1$ are integers and $m\ge2$. Let
\[
          g_0=\sum_{i\ge0}u_i b^{-i} e_i,\qquad u_i\in\Z ,
\]
where $|D|,|u_i|\le b^{C_2 L}$ for some fixed $C_2\ge1$, and at most $m$ coefficients through index $T$, including zero, are nonzero. If $F_D(\sum_i u_i b^{-i})=0$ as an ordinary numerical equality, then
\begin{equation}\label{carryineq}
                         |F_D(g_0)|_T\ll Lm^g
\end{equation}
with a constant depending only on $F,b,C_2$.
\end{lemma}

\begin{proof}
Write the formal identity
\[
           F_D\left(\sum_{i\ge0}u_i Z^i\right)=\sum_{i\ge0}a_i Z^i .
\]
All $a_i$ are integers. On $[n,n+1)$ the step $F_D(g_0)$ equals $b^{-n}C_n$, with integer
\[
                 C_n=\sum_{i=0}^n a_i b^{n-i}
                         =-\sum_{l\ge1}a_{n+l}b^{-l}.
\]
The second equality uses the numerical hypothesis and absolute convergence at $1/b$. For any $l\ge0$, each power of degree at most $g$ contributing up to $T+l$ uses at most $m+l$ possible input indices per factor. Expanding and summing absolute values gives
\[
                 \sum_{i\le T+l}|a_i|\le b^{O(L)}(m+l)^g.
\]
Consequently $|C_T|\le b^{O(L)}m^g$. The recurrence $C_n=b C_{n-1}+a_n$ implies
\[
 (b-1)\sum_{0\le n<T}|C_n|
       \le |C_T|+\sum_{1\le n\le T}|a_n|
       \le b^{O(L)}m^g .
\]
The first inequality follows by summing $b|C_{n-1}|\le |C_n|+|a_n|$ and discarding $-|C_0|$.

Cut $[0,T)$ at zero and each positive integer $i<T$ with $a_i\ne0$. Padding by the index zero, the possible starts are sums of $g$ choices from at most $m+1$ indices. There are at most $M_0=(m+1)^g$ pieces. On each, either the carries vanish throughout or their absolute values grow by the factor $b$ at each step. A nonzero piece of length $l$ therefore contributes at least $b^{l-1}$ to the sum of absolute carries.

Pad the lengths of the nonzero pieces with zeroes to a list of $M_0$ entries. The average of $b^l$ over this list is at most $1+b^{O(L)}m^g/M_0\le b^{O(L)}$. By convexity the average of $l$ is $O(L)$. Their sum is the length of the nonzero set, proving \eqref{carryineq}.
\end{proof}

\section{Uniformity in the multiplier}\label{uniform}

\subsection{Removing prime factors}

We use the successive divisions of Cai \cite[Section 3]{Cai}, who also describes Anderson's earlier use of projection and division \cite[p.~3]{Cai}. At each stage we divide selected \emph{values} of the step. The cost is measured using identities for the product of jumps.

Write $\Z_{(p)}$ for the ring of rationals whose denominators are prime to $p$. We work on initial intervals and may extend the steps by zero beyond their right endpoints.

\begin{lemma}\label{divide}
Let $F$ be an integral polynomial of degree $g$ with leading coefficient prime to $p$, and let $q$ be a power of $p$ with $q\ge g$. Suppose $p\mid D$, a step $f$ over $\Z_{(p)}$ has at most $m\ge2$ jumps before $U$, and $|F_D(f)|_U\le V$. There is a step $f'$ with at most $m$ jumps before $U/q$ satisfying
\begin{equation}\label{divbound}
 |F_{D/p}(f')|_{U/q}
       \le \left(1+g^2m^{g-1+s_p(q-g)}\right)V .
\end{equation}
\end{lemma}

\begin{proof}
Let $\ell$ be the leading coefficient and let a bar denote reduction modulo $p$. As $p\mid D$, $\overline{F_D}(X)=\bar\ell X^g$. By \eqref{frob},
\[
        \bar f(t/q)=\bar\ell^{-1}
        \left(\bar f^{\star(q-g)}\star\overline{F_D(f)}\right)(t).
\]
By Lemma~\ref{stepest}, $\bar f$ is nonzero on length at most $m^{s_p(q-g)}V/q$ before $U/q$. Set $f'(t)=f(t)/p$ if $\bar f(t)=0$, and $f'(t)=0$ otherwise. No new jump is created, since a constant value becomes a constant value. The steps $f$ and $pf'$ differ on length at most $m^{s_p(q-g)}V/q$ on the shortened interval. Apply \eqref{poly} with $d=g$ and use
\[
                F_D(pf')=p^g F_{D/p}(f').
\]
Multiplication by $p^g$ preserves the nonzero set over $\Z_{(p)}$. This proves \eqref{divbound}.
\end{proof}

\subsection{Choice of a prime}

Let $F$ be the primitive irreducible polynomial of $x$ in Proposition~\ref{scalar}. Exclude the finitely many primes dividing $b$, its leading coefficient or its discriminant. Call a remaining prime eligible if $F$ has no root modulo that prime. By the Frobenius factorization law and the Chebotarev density theorem \cite[Sections 2 and 3]{Lenstra}, the number of eligible primes up to $W$ is asymptotic to $\rho W/\log W$. Indeed, having a root corresponds to a cycle of length one in the action on conjugates. That action is transitive. The average number of fixed roots is one by double counting pairs of a group element and a root it fixes. The identity fixes $g>1$, so some element fixes none and $\rho>0$. Partial summation gives
\begin{equation}\label{density}
           \sum_{\substack{p\le W\\ p\ \mathrm{eligible}}}
                    \frac{\log p}{p}=(\rho+o(1))\log W .
\end{equation}
Omitting any fixed finite initial interval leaves this asymptotic unchanged.

\begin{lemma}\label{choice}
For all sufficiently large $T$, uniformly over $1\le |D|\le T^\nu$ in Proposition~\ref{scalar}, we may choose an eligible prime larger than any prescribed fixed threshold such that
\begin{equation}\label{prime}
 p\le W=(\log R)^{1/(2g!)},\qquad
 v_p(D)\le\frac{\log R}{100p(A+1)\log\log R}.
\end{equation}
\end{lemma}

\begin{proof}
If every eligible prime above the threshold and at most $W$ violated the valuation bound, summing over these primes would give
\begin{align*}
 \log |D| &\ge \sum_p v_p(D)\log p\\
 &\ge \frac{\log R}{100(A+1)\log\log R}
                        (\rho+o(1))\log W\\
 &\ge \frac{\rho\log R}{400(A+1)g!}
\end{align*}
by \eqref{density}. This contradicts \eqref{nu} and $\log R\sim\log T$ for large $T$. The error concerns only a fixed polynomial and threshold.
\end{proof}

\subsection{From a sparse expansion to a periodic step}

\begin{proof}[Proof of Proposition~\ref{scalar}]
Assume \eqref{signed} with at most $(\log R)^A$ nonzero coefficients from index one through $T$. Set $m=2+\floor{(\log R)^A}$. The initial step $g_0$ of Lemma~\ref{carry} has values in $\Z_{(p)}$ for each eligible prime and at most $m$ jumps before $T$. The numerical identity is $F_D(Dx)=0$. As $T^\nu\le b^L$, Lemma~\ref{carry} gives
\[
                          |F_D(g_0)|_T\ll Lm^g .
\]
Take the prime in Lemma~\ref{choice} above $g$, $3$, and the threshold of Theorem~\ref{local} for $g,a=A+1$. Write $s'=v_p(D)$. Iterate Lemma~\ref{divide} with $q=p$ for $s'$ divisions. Now $s_p(p-g)=p-g$, so at each step the logarithm of the loss factor is at most $2p(A+1)\log\log R$ for large $R$, uniformly in this range of $p$. By \eqref{prime} the product of these factors is at most $R^{1/50}$. Also $s'\log p\le(\log R)/10$ eventually. The final step $v$ and integer $D'=D/p^{s'}$ therefore satisfy, with $U=T/p^{s'}$,
\begin{equation}\label{post}
     U\ge LR^{9/10},\qquad \jump_U(v)\le m,\qquad
     |F_{D'}(v)|_U\le LR^{1/10}.
\end{equation}

Reduce $v$ to a step $h$ over $\F_p$ and put $P=\bar\ell^{-1}\overline{F_{D'}}$. Since $D'$ is a unit at $p$, the polynomial $P$ is monic, squarefree and rootless over $\F_p$. From now on use $q=p^{g!}$. Each irreducible factor of $P$ has degree dividing $g!$, so $P$ divides $X^q-X$. Evaluate on $h$, then use \eqref{frob} and Lemma~\ref{stepest} to obtain
\begin{align*}
 |P(h)|_U&\le LR^{1/10},\\
 |h(\,\cdot\,/q)-h|_U
       &\le (q+1)m^q LR^{1/10}.
\end{align*}
Indeed the quotient polynomial contributes at most $q+1$ monomials, each with at most $m^q$ jumps upon evaluation. By \eqref{prime}, $q\le\sqrt{\log R}$ and hence
\[
                  \log\big((q+1)m^q\big)
                         \ll_A \sqrt{\log R}\log\log R=o(\log R).
\]
All these estimates are uniform in the selected prime.

Let $V_0=LR^{1/2}$ and $G(t)=h(V_0t)$. We have $V_0q^4<U$ for sufficiently large $R$. Rescaling commutes with the step product, and support lengths are divided by $V_0$. Thus
\begin{equation}\label{almost}
           |P(G)|_{q^4}\le R^{-1/3},\qquad
           |G(\,\cdot\,/q)-G|_{q^4}\le R^{-1/3}.
\end{equation}
The step $G$ has at most $m$ jumps in this interval.

Extend $G$ from $[1,q)$ to the positive half-line by $f(qt)=f(t)$. Use the right-hand value at each seam. There are at most $m+1$ jumps per period. Take
\[
                   k=\floor{\frac{\log R}{5000\log q}}
\]
and cut off at $q^{-100k}$ as in Theorem~\ref{local}. We claim
\begin{equation}\label{cut}
 |F_*-G|_{q^4}\le q^{-100k}+(1+3q^3)R^{-1/3}.
\end{equation}
Below the cutoff charge the full length. Between the cutoff and $1$, a disagreement with the value in $[1,q)$ requires a failure of $G(u)=G(u/q)$ for $u=q^i t$ at some $i\ge1$. The total cost is at most $R^{-1/3}\sum_{i\ge1}q^{-i}$. Between $q$ and $q^4$ at most three divisions by $q$ are needed. Each exceptional length pulls back at cost at most $q^3R^{-1/3}$. This proves \eqref{cut}.

On $[0,q^4)$ both steps have at most $(100k+5)(m+2)$ jumps, including the cutoff and seams. Combining \eqref{poly}, \eqref{almost} and \eqref{cut} yields
\begin{align*}
 |P(F_*)|_{q^4}
 &\le R^{-1/3}+(\log R)^{O_{g,A}(1)}
        \big(q^{-100k}+(1+3q^3)R^{-1/3}\big)\\
 &\le q^{-50k}.
\end{align*}
For the last inequality, the floor gives
\[
                 q^{-50} R^{1/100}\le q^{50k}\le R^{1/100}.
\]
Thus $q^{50k}$ dominates every fixed power of $\log R$ and is small compared with $R^{1/3}$ divided by any fixed power of $\log R$. Furthermore $k\gg\log R/\log\log R$ and hence $k^{A+1}>m+1$ eventually. Theorem~\ref{local} would now require more than $m+1$ jumps of $f$ per period, a contradiction.
\end{proof}

\section{Uniformity over algebraic linear forms}\label{vector}

Applying Proposition~\ref{scalar} separately to each $h_{i_*}\cdot\alpha$ would allow the minimal polynomial and its bad primes to vary with the height of $h$. We now reduce the question to a fixed finite list of applications of that proposition.

Let $\mathcal K=\Q(\alpha_1,\ldots,\alpha_d)$ have degree $G$, under the hypotheses of Theorem~\ref{main}. Let $\mathcal A$ be a fixed finite set of positive integers containing $1$ and every $c^r$ used in the dependent residue classes. Write
\[
       w=a\sum_{j=1}^d \ell_j\alpha_j,\qquad
       a\in\mathcal A,\quad 0\ne\ell\in\Z^d,\quad
       H=\max(2,|\ell|_\infty).
\]
Every such $w$ is irrational by rational independence with $1$.

\begin{lemma}\label{cramer}
In each intermediate field $\Q\subsetneq F\subseteq\mathcal K$ choose a primitive element $\gamma_F\in(0,1)$. There is a constant $C_3\ge1$ such that for every $w$ above, with $F=\Q(w)$, there are an integer $D$ and an integral polynomial $P$ satisfying
\[
 \begin{gathered}
 D\gamma_F=P(w),\qquad \deg P<[F : \Q],\\
             1\le D\le H^{C_3},\qquad
             \max_i |[X^i]P|\le H^{C_3}.
 \end{gathered}
\]
Moreover $|w|\gg H^{-(G-1)}$.
\end{lemma}

\begin{proof}
There are finitely many intermediate fields by passing to a finite Galois closure. Each admits a primitive element by separability, which can be translated by an integer into $(0,1)$. Use a fixed rational basis of $\mathcal K$. For $e=[F : \Q]$, the coordinates of $1,w,\ldots,w^{e-1}$ are rational polynomials in $\ell$ from a finite list. Their denominators and those of the coordinates of the $\gamma_F$ are cleared by one fixed integer. In the resulting system of $G$ rows and $e$ unknowns the columns are independent. Solve on a nonsingular $e$-row minor by Cramer's rule. The solution works on all rows because $\gamma_F$ is in the span. Taking the absolute value of the determinant for $D$ and adjusting signs gives the assertion, since all the minors have polynomial height in $H$.

For the last statement multiply $w$ by a fixed positive integer which clears the denominators of all $\alpha_j$ in the ring of integers. The absolute field norm of the resulting nonzero algebraic integer is at least one. Every other conjugate factor, counted with multiplicity, is $O(H)$. Dividing proves the bound.
\end{proof}

\begin{prop}\label{vecsig}
Let $A=\ceil B+6$. For some $\delta_0>0$ and all large $T$, uniformly for $H\le T^{\delta_0}$,
\[
                         L_b(w,T)>(\log T)^A .
\]
\end{prop}

\begin{proof}
Take $A'=GA+2$ and let $\nu_*>0$ be the least value in \eqref{nu} for the finite collection of $\gamma_F$ with exponent $A'$. Fix
\[
                        0<\delta_0<\min(1,\nu_*/C_3).
\]
Suppose the asserted estimate fails. Nearest-integer rounding gives $w=\sum_{i\ge0}u_i b^{-i}$ with $|u_0|\ll H$, $|u_i|\le(b+1)/2$ at positive indices, and at most $2(\log T)^A$ occupied positive indices through $T$. Apply Lemma~\ref{cramer} and form
\[
               \sum_{j\ge0}v_j Z^j
                   =P\left(\sum_{i\ge0}u_i Z^i\right).
\]
Through degree $T$, only indices which are sums of at most $G-1$ occupied indices or zero can occur. There are $O((1+(\log T)^A)^{G-1})$ possibilities. Counting ordered tuples contributing to a coefficient gives, at every index,
\[
                          |v_j|\ll T^{C_4}(j+1)^G
\]
with a fixed $C_4$. The coefficients are integral and evaluation at $1/b$ gives $D\gamma_F$.

Proposition~\ref{scalar} bounds all coefficients, including the tail. To meet that requirement write
\[
                    U=\sum_{j>T}v_j b^{T-j}.
\]
Add $\floor U$ to $v_T$ and replace all later coefficients by the ordinary digits of $\{U\}$. This leaves the value at $1/b$ unchanged and adds at most one occupied position up to $T$. Since $|U|\ll T^{C_4+G}$, every coefficient is now bounded by $b^L$ with $L=\ceil{C_1\log_b(2T)}$ for a sufficiently large fixed $C_1$. Also $D\le T^{\nu_*}$. The support bound through $T$ is smaller than $(\log(T/L))^{A'}$ for all sufficiently large $T$. This contradicts Proposition~\ref{scalar} for $\gamma_F$.
\end{proof}

The lower bound for $|w|$ in Lemma~\ref{cramer} verifies \eqref{finType}. It is needed in the independent leading case as well, since cancellation within a row can move the digit interval to an earlier position. Only the dependent case needs the additional estimate of Proposition~\ref{vecsig}.

\section{Concentration with different observation lengths}\label{conc}

\subsection{A prefix inequality}

We first give the version of bounded-difference concentration we need. It follows the exponential moment proofs of Hoeffding \cite{Hoeffding} and Azuma \cite{Azuma}.

\begin{lemma}\label{tail}
Let $U_j$, $1\le j\le l$, be complex martingale differences for an increasing filtration $(\mathcal G_j)_{j=0}^l$. If $|U_j|\le2$, then for $u>0$,
\[
 \PP\left(\max_{1\le r\le l}\left|\sum_{j\le r}U_j\right|
                    \ge u\sqrt l\right)\le4l\exp(-u^2/16).
\]
\end{lemma}

\begin{proof}
Each real or imaginary part $V_j$ belongs to $[-2,2]$ and has conditional mean zero given $\mathcal G_{j-1}$. Dominating the exponential by the chord between the endpoints gives, for $v\in\R$,
\[
              \E(e^{vV_j}\mid\mathcal G_{j-1})
                    \le\cosh(2v)\le\exp(2v^2).
\]
The last bound follows by comparing the power series. Iteration bounds the exponential moment at any prefix by $\exp(2lv^2)$. For the positive tail at $u\sqrt{l/2}$ take $v=u/(4\sqrt{2l})$ in Markov's inequality. The resulting bound is $\exp(-u^2/16)$. For a complex number of modulus at least $u\sqrt l$, one signed component reaches $u\sqrt{l/2}$. Sum over the four choices and $l$ prefixes.
\end{proof}

\subsection{Ordering the digit intervals}

Suppose that for each $N$ we are given a deterministic collection $\mathcal H_N$ of modes of cardinality at most $N^{C'}$ for some fixed $C'$. Assume \eqref{mode} uniformly. For each mode, assign any subset of the times in $I_N$ to successful lengths $1\le t\le\delta N$, one length per assigned time. Let $m_t=m_t(h)$ and $m_\infty=m_\infty(h)$ be the counts at each length and the number of unassigned times. The assignments are deterministic. They may also be made using any tests that directly guarantee \eqref{smallmean}.

For each length separately, keep the class split of Section~\ref{conditioning} and split further by residue modulo
\[
                     L_t=\ceil{C_5(t+\log N)} .
\]
Take $C_5$ sufficiently large depending on $C_0,b$ and the bases. For two consecutive times $n<n'$ in one final class, \eqref{spaced} gives
\[
                       k_n+J_N\le k_{n'}-t-1.
\]
The intervals of recently exposed digits $[k_n-t,k_n+J_N]$ are therefore ordered and disjoint. The exponentials themselves can share all earlier digits.

For fixed $h,y$ define at an assigned time
\[
              U_n(y)=W_n(y)-\E(W_n(y)\mid\calF_{k_n-t-1}).
\]
Its modulus is at most two. In a class with times $n_1<\cdots<n_l$, put $\mathcal G_j=\calF_{k_{n_j}+J_N}$ for $j\ge1$ and $\mathcal G_0=\calF_0$. Each $U_{n_j}(y)$ is measurable for $\mathcal G_j$, and $\mathcal G_{j-1}\subseteq\calF_{k_{n_j}-t-1}$. The tower property gives conditional mean zero for the required filtration. Thus Lemma~\ref{tail} applies within every class.

\begin{prop}[Block bound]\label{master}
Under these assumptions and \eqref{net}, for each $\zeta>0$ almost surely for every sufficiently large dyadic $N$ and every $h\in\mathcal H_N$,
\begin{align}
 &\sup_{y\in Y}\max_{N\le L\le2N}
       \left|\sum_{N\le n<L}\ee(h\cdot Z_n(y))\right|\notag\\
 &\quad\ll 1+m_\infty+
        N^{\kappa/2+\zeta}\sum_{t:m_t>0}\sqrt{(t+\log N)m_t}.
       \label{masterbound}
\end{align}
\end{prop}

\begin{proof}
Cover $Y$ by balls of radius $c_s^{-4N}$ as in \eqref{net}. The number of centers is at most $\exp(C_6 N^\kappa)$. Apply Lemma~\ref{tail} to each center with $u=N^{\kappa/2+\zeta}$. For any one mode there are at most $N$ nonempty classes in total. A union bound shows that the probability of any prefix failure is at most
\[
              4N^{C'+2}\exp(C_6 N^\kappa-N^{\kappa+2\zeta}/16).
\]
This is summable over dyadic $N$, even for $\kappa=0$. By the first Borel--Cantelli lemma there is an event of probability one on which every centered prefix is eventually bounded by $u\sqrt l$ at every center, for every class and every mode under consideration. No independence between these tests has been used.

For a fixed length the number of classes is $O(t+\log N)$, including the bounded number of dependent residue classes. The times below any cutoff $L$ in each class are a prefix. Since the class sizes sum to $m_t$, Cauchy--Schwarz bounds the sum of the centered contributions for this length by
\[
                         O\big(u\sqrt{(t+\log N)m_t}\big).
\]
By \eqref{smallmean} and \eqref{trunc}, adding conditional means and replacing truncations by the original exponentials costs $O(N^{-9})$ in all. Each unassigned time costs at most one.

Finally the original exponential is Lipschitz as a function of $y$ with constant at most $2\pi sd N^C c_s^{2N}$. Passing from a center to a point of the corresponding ball thus costs $O(N^{C+1}c_s^{-2N})$ in the whole prefix. This proves \eqref{masterbound}.
\end{proof}

\section{From block bounds to Weyl sums}\label{assembly}

\subsection{Independent leading base}

Assign lengths as in Corollary~\ref{counts}. Proposition~\ref{master} applies to the modes with $c\perp b$ satisfying \eqref{mode}, with any prescribed polynomial bound on their number. For $0<\eta<1$ and $D=D(b,\eta)$, the sum for each length is bounded using
\begin{align*}
    \sqrt{(t+\log N)m_t}
       &\ll (N K_N^D)^{1/2}
              (1+(\log N)/t)^{1/2}t^{\eta/2}\\
       &\ll N^{(1+\eta)/2}K_N^{D/2}(\log N)^{1/2}.
\end{align*}
There are $O(\log N)$ lengths. Including $m_\infty$, we bound every prefix of the block, uniformly in $y$ and the chosen modes, by
\begin{equation}\label{indblock}
 O\left(N^{(1+\kappa+\eta)/2+\zeta}K_N^{D/2}
                  (\log N)^2+K_N^D N^\eta\right).
\end{equation}
In \eqref{logvar}, choose $\eta$ and $\zeta$ sufficiently small in terms of $\eps$. Once $\eta$ is fixed, all powers of $\log N$ are fixed, however large $D$ may be. The resulting bound is $O(N^{(1+\kappa)/2+\eps})$. Under \eqref{powvar} the two exponents, apart from $\zeta$ and logarithms, are $(1+\kappa+\chi)/2$ and $\chi$. Since $\chi+\kappa<1$, the first is greater. This gives $O(N^{(1+\kappa+\chi)/2+\eps})$.

\subsection{Dependent leading base}

Now suppose $c\not\perp b$ and $1,\alpha_1,\ldots,\alpha_d$ are algebraic numbers linearly independent over $\Q$. Assume \eqref{logvar}. For a fixed nonzero mode choose any $0<\lambda<1$ and set $T=\floor{N^\lambda}$. For all sufficiently large $N$, $T\le\delta N$. The active coefficient in each residue class is $c^r z$. Proposition~\ref{vecsig}, with $\ell=h_{i_*}$, gives
\[
        G_n(T)\ge L_b(c^r z,T)-1
                 >(\log T)^{\ceil B+6}-1>K_N.
\]
This holds throughout $I_N$, since there are only finitely many $r$. Assign length $T$ to every time. The block estimate becomes
\begin{equation}\label{depblock}
                       O(N^{(1+\kappa+\lambda)/2+\zeta})
\end{equation}
uniformly for block prefixes and translations. For fixed modes $\lambda$ and $\zeta$ can be taken arbitrarily small.

\subsection{Summing and growing the height}

A bound $O(N^\beta)$, $\beta>0$, for every prefix of all sufficiently large dyadic blocks implies $O(M^\beta)$ for the sum through time $M-1$. Indeed all earlier full blocks form a geometric series, and the finitely many exceptional initial blocks contribute a sample-dependent constant. We count time zero separately. Applying this argument to \eqref{indblock} and \eqref{depblock} proves Theorem~\ref{main}(i) and the fixed-mode assertions of Theorem~\ref{indep}. Take countable intersections over the integer modes and over a sequence of positive losses tending to zero.

For the uniform-height versions of Theorem~\ref{indep}, take all $0<|h|_\infty\le N^{2J}$. The lower bound on $|z|$ follows from \eqref{finType}, automatically in the scalar case. The number of modes is polynomial, so \eqref{indblock} holds simultaneously. When summing through $M-1$ discard the blocks beginning below $\sqrt M$ at cost $O(\sqrt M)$. The remaining blocks allow $|h|_\infty\le M^J$. Since the exponents above are at least $1/2$, this proves the same bounds for the growing range. It suffices to intersect events over positive integers $J$. Weyl's criterion \cite{Weyl} gives uniform distribution from the fixed-mode conclusions. More explicitly, convergence for finite trigonometric polynomials follows by linearity and extends first to continuous functions by uniform approximation and then to boxes by continuous upper and lower approximations, all uniformly over $Y$.

\begin{prop}[A short range of algebraic modes]\label{shortheight}
Under the assumptions of Theorem~\ref{main}, let
\[
 \lambda=(1-\kappa)/4,\qquad
 \sigma=\lambda\delta_0/8 ,
\]
where $\delta_0$ is as in Proposition~\ref{vecsig}. In dimension one we may instead take $\delta_0=\nu$ from \eqref{nu} with $A=\ceil B+6$ and $x=\{\alpha_1\}$. Almost surely
\begin{equation}\label{powerweyl}
        \sup_{\substack{y\in Y\\0<|h|_\infty\le M^{2\sigma}}}
               |S_M(h,y)|\ll M^{1-\lambda}.
\end{equation}
\end{prop}

\begin{proof}
In a block take $|h|_\infty\le N^{4\sigma}$. Lemma~\ref{cramer} gives the needed \eqref{mode}. For a dependent leading base take $T=\floor{N^\lambda}$. Since $4\sigma=\lambda\delta_0/2$, the active row has $H\le T^{\delta_0}$ for all sufficiently large $N$. Hence Proposition~\ref{vecsig} again gives success throughout the block. In the scalar case using $\delta_0=\nu$, each integer $D=c^r h_{i_*1}$ has $1\le |D|\le T^\nu$ eventually. Apply \eqref{mult} with $C_1=2$ and use
\[
          \tfrac12(\log(T/L))^{\ceil B+6}-1>K_N
\]
for all sufficiently large $N$. Thus \eqref{depblock} holds simultaneously for the indicated modes.

For independent leading bases use \eqref{indblock} with $\eta=\lambda$. Choose $\zeta<\lambda/2$. Since
\[
             (1+\kappa+\lambda)/2=1-3\lambda/2,
\]
both bounds are $O(N^{1-\lambda})$ after absorbing all powers of $\log N$. The modes in the two cases together exhaust the height range. Sum the dyadic blocks beginning at $N\ge\sqrt M$ and bound the earlier terms trivially as above.
\end{proof}

\section{Discrepancy and digit words}\label{disc}

We give an elementary smoothing argument to make explicit the cost of using a finite list of modes. The sharper classical Erd\H os--Tur\'an--Koksma inequality \cite[Chapter 2]{KN} replaces the $H^{-1/2}$ error below by an error of order $H^{-1}$. The simpler version suffices because we reserved part of the height range.

\begin{lemma}\label{smooth}
If $\mu$ is a probability measure on $\T^r$ and $H\ge2$ is an integer then
\[
 \sup_I|\mu(I)-|I||\ll_r H^{-1/2}
       +(\log(2H))^r \max_{0<|h|_\infty\le H}|\widehat\mu(h)|,
\]
where $I$ runs over half-open boxes and $|I|$ denotes Haar measure.
\end{lemma}

\begin{proof}
Use the one-dimensional Fej\'er kernel
\[
                   K_H(x)=H^{-1}\left|\sum_{j=0}^{H-1}\ee(jx)\right|^2.
\]
It is nonnegative, of integral one, supported in Fourier frequencies $|m|<H$, with Fourier coefficients of modulus at most one. The geometric series gives $K_H(x)\le1/(4H\dd x^2)$ off zero. Let $\Delta=H^{-1/2}$ and first assume $H\ge16$. The product kernel $K$ in $r$ coordinates assigns mass $O_r((H\Delta)^{-1})$ to the complement of the cube of radius $\Delta$. This follows by integrating the one-dimensional bound and taking a union over the coordinates.

Let $I^+$ and $I^-$ denote the products obtained by enlarging and shrinking each arc of $I$ by $\Delta$ on both sides. Cap enlarged intervals at the whole circle, leave full circles unchanged and set overly shortened intervals to the empty set. Both volumes differ from $|I|$ by $O_r(\Delta)$. At each point we have
\[
 \1_{I^-}*K-O_r((H\Delta)^{-1})
       \le\1_I\le \1_{I^+}*K+O_r((H\Delta)^{-1}).
\]
Here $*$ is ordinary convolution on the torus. To check the upper inequality at a point in $I$, almost every displacement of maximum norm less than $\Delta$ leaves the point inside $I^+$. The lower inequality follows by the same argument outside $I$. This proof works also when $\mu$ charges the boundary.

The Fourier coefficients of either box indicator are bounded by
\[
                  \prod_{j=1}^r\max(1,|h_j|)^{-1},
\]
by integrating exponentials on intervals. Integrate the two finite Fourier expansions against $\mu$. Their zero modes give the volumes. Summing the displayed bound over the other frequencies gives $O_r((\log(2H))^r)$. This proves the assertion for $H\ge16$. Increase the constant for smaller $H$.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{main} and \ref{indep}]
Use the empirical measure of \eqref{orbit}. Its Fourier coefficients have absolute value $|S_M(h,y)|/M$. With $H=\floor{M^{2\sigma}}$, Proposition~\ref{shortheight} and Lemma~\ref{smooth} give
\[
             D_M^*(y)\ll M^{-\sigma}
                      +(\log(2M))^{sd} M^{-\lambda}\ll M^{-\sigma}
\]
uniformly in $y$. In the scalar case, substituting \eqref{nu} into $\sigma=\lambda\nu/8$ gives the value stated in Theorem~\ref{main}. For the uniform-height cases in Theorem~\ref{indep} take $H=M^2$ and apply the Weyl sum bounds with $\eps/2$ in place of $\eps$. The logarithmic factor is absorbed in the remaining loss.
\end{proof}

\subsection{Words with growing lengths}

For each coordinate $(i,j)$ choose a word of length $l_{ij}$ in the alphabet of base $c_i$, allowing an empty word. Write $W_M$ for the number of $0\le n<M$ for which all the words begin at position $n+1$ in the corresponding expansions of $\alpha_jX+y_j$. This is a single box test. Under Theorem~\ref{main},
\begin{equation}\label{words}
                    W_M=M\prod_{i,j}c_i^{-l_{ij}}+O(M^{1-\sigma})
\end{equation}
almost surely, uniformly over the words, their lengths and $y\in Y$. Thus when the total length measured in natural logarithms satisfies
\[
                     \sum_{i,j}l_{ij}\log c_i
                                   \le(\sigma-\tau)\log M
\]
with $0<\tau<\sigma$, every such joint word has relative error $O(M^{-\tau})$. The words may be chosen after seeing the sample because the discrepancy bound already holds for every box.

For instance, with one multiplier and one target base $c$, every word of length $\floor{(\sigma/2)\log_c M}$ occurs among the first $M$ starting positions for all sufficiently large $M$. When $c\perp b$, \eqref{indepD} improves this conclusion. For a fixed translation and any $\tau>0$ with $\tau<1/2$, all words of length at most $(1/2-\tau)\log_c M$ have relative error $O(M^{-\tau/2})$. This follows by taking $\eps=\tau/2$ and using the box volume lower bound $M^{-1/2+\tau}$.

One can also restrict the interval of times. If a box assertion holds for every prefix with absolute error $O(M^{1-\sigma})$, subtracting two prefix counts gives that same absolute error for any interval of times in $[0,M)$. Consequently for fixed words, all intervals of length at least $M^{1-\sigma+\tau}$ have the expected frequencies with error $O(M^{-\tau})$ for every $0<\tau<\sigma$.

\section{An alternative input from ramification}\label{ram}

This section gives a power lower bound for the number of occupied positions of a fixed algebraic multiplier under a local hypothesis. We continue to use the step algebra, the carry bound and division, but do not invoke Theorem~\ref{local}. The projection idea for an Eisenstein relation is due to Anderson as recorded by Cai \cite[p.~3 and reference 8]{Cai}. We use two elements with product $p$ in a localized ring. Their reductions are both nilpotent, so neither needs to generate the field.

\subsection{Statement and notation}

Let $\alpha$ be a real algebraic irrational, let $K=\Q(\alpha)$ have degree $g$, and suppose there is a prime $p\nmid b$ such that
\begin{equation}\label{ramhyp}
               p\Ord_K=\prod_{\mathfrak p\mid p}
                          \mathfrak p^{e_{\mathfrak p}},
                    \qquad e_{\mathfrak p}\ge2
                     \quad\text{for every }\mathfrak p\mid p.
\end{equation}
Here $\Ord_K$ is the ring of integers. Fix an integer $h_0>0$ for which $\xi=h_0\alpha$ is integral. Put $\Ord=\Ord_K\otimes_\Z\Z_{(p)}$. Since $\Z[\xi]$ has finite index in $\Ord_K$, there exists $c_0\ge0$ integral with $p^{c_0}\Ord\subseteq\Z_{(p)}[\xi]$. Let $q$ be the least power of $p$ at least $g$, and set
\begin{equation}\label{ramconstants}
 \begin{split}
   A_p&=g-1+s_p(q-g),\\
   B_p&=(g-1)(p+1+c_0(p-1)),\\
   E(s)&=B_p+A_p s .
 \end{split}
\end{equation}

\begin{theorem}\label{ramsupport}
Suppose
\[
         D\alpha=\sum_{i\ge0}u_i b^{-i},\quad
         1\le |D|\le b^L,\quad |u_i|\le b^L
\]
with integer $D,u_i$ and integer $L\ge1$. Write $r$ for the number of nonzero coefficients at $1\le i\le T$. Under \eqref{ramhyp} we have
\begin{equation}\label{ramsup}
               r+2\gg (T/L)^{1/E(v_p(D))}
\end{equation}
uniformly for integers $T\ge1$ and these representations. The implicit constant can depend on $\alpha,b,p,h_0,c_0$.
\end{theorem}

For fixed $D\ne0$, choose $L$ sufficiently large to allow the nearest-integer expansion of $D\alpha$, including its integer part. The rounding argument of Section~\ref{fixedarith} gives
\begin{equation}\label{ramdistance}
              L_b(D\alpha,T)\gg_D T^{1/E(v_p(D))}
                       \quad(T\ \text{large}).
\end{equation}

\subsection{A pair of nilpotent reductions}

By the Chinese remainder theorem choose $\pi\in\Ord_K$ with valuation exactly one at each prime over $p$. To do this prescribe a nonzero class in $\mathfrak p/\mathfrak p^2$ for each of these primes, then solve the simultaneous congruences modulo the pairwise coprime squares. Since $e_{\mathfrak p}\ge2$, the element $\tau=p/\pi$ has positive valuation at every prime over $p$ as well. In particular $\tau\in\Ord$. The valuation criterion here follows by factoring fractional ideals and inverting rational primes other than $p$.

A sufficiently high power of either element belongs to $p\Ord$, because at each $\mathfrak p\mid p$ it suffices for the valuation to be at least $e_{\mathfrak p}$. Thus in $\Ord$ we have
\begin{equation}\label{pair}
       \pi\tau=p,\qquad \pi^{p^l},\tau^{p^l}\in p\Ord
                    \quad\text{for some fixed }l\ge1.
\end{equation}
Conversely, a pair with \eqref{pair} would have positive integral valuations at every such prime, whose sum at $\mathfrak p$ is $e_{\mathfrak p}$. This explains exactly the hypothesis needed for the argument.

\subsection{Approximate polynomial relations}

\begin{proof}[Proof of Theorem~\ref{ramsupport}]
Let $F$ be the monic integral minimal polynomial of $\xi$, and put $m=r+2$, $s=v_p(D)$. Begin with the step having jump $h_0u_i b^{-i}$ at $i$. Lemma~\ref{carry} gives initial residual length $O(Lm^g)$ for $F_D$. The factor $h_0$ merely changes $C_2$ there by a fixed amount. Use Lemma~\ref{divide} $s$ times with $q$ from \eqref{ramconstants}, then divide the final step by the remaining unit $D'=D/p^s$. Since $F_{D'}(D'v)=(D')^g F(v)$, the resulting step $v$ over $\Z_{(p)}$ has
\begin{equation}\label{ramres}
 \begin{split}
    U&=T/q^s,\qquad \jump_U(v)\le m,\\
    V&=|F(v)|_U\le C^{s+1}L m^{g+A_p s}
 \end{split}
\end{equation}
for a fixed $C$.

Take an integral basis $w_1,\ldots,w_g$ of $\Ord_K$, also a $\Z_{(p)}$-basis of $\Ord$. For $u\in\Ord$ let $P_u$ denote the polynomial of degree less than $g$ over $\Z_{(p)}$ representing $p^{c_0}u$ at $\xi$. Existence follows from the choice of $c_0$ and monic division by $F$. Uniqueness follows from the degree of $\xi$. Hence the map $u\mapsto P_u$ is $\Z_{(p)}$-linear.

Start at level $j=c_0$ with $V_u=P_u(v)$ for every $u\in\Ord$. The union of all jumps before $U$ has size at most $g m^{g-1}$, by taking the union over the monomials of degrees zero through $g-1$. At each level we keep a linear map from $\Ord$ to steps and measure the following $g+1$ residuals, with the first expression taken for all basis elements $w$.
\begin{equation}\label{reslist}
           V_w^{\star p}-p^{j(p-1)}V_{w^p},
           \qquad V_\pi\star V_\tau-p^{2j+1}e_0 .
\end{equation}
Initially these are polynomials in $v$ of degrees at most $p(g-1)$ which vanish when evaluated numerically at $\xi$. By monic division each is $F(v)$ times a polynomial of degree at most $p(g-1)-g$ in the step algebra. The translated-support bound gives a common upper bound $U_{c_0}$ on their nonzero lengths with
\begin{equation}\label{initram}
                        U_{c_0}\ll m^{p(g-1)-g}V.
\end{equation}

Suppose $j>0$ and $U_j$ bounds each residual on the current interval $[0,W)$. Reducing the first $g$ expressions in \eqref{reslist} modulo $p$ and applying \eqref{frob} shows that for each basis element $w$, the step $V_w$ is divisible by $p$ outside length at most $U_j/p$ on $[0,W/p)$. Set its exceptional values to zero and divide the remaining values by $p$. Extend the resulting steps by linearity to all $u$, denoting the new values by $V'_u$. The union of the jump locations cannot increase. For every $u$ we have $pV'_u=V_u$ outside the common union of the exceptional sets, of length at most $gU_j/p$.

Replace $V_u$ by $pV'_u$ in \eqref{reslist}. The telescoping estimate following Lemma~\ref{stepest} bounds the increase of each length by $O(m^{(g-1)(p-1)}U_j)$. Factoring $p^p$ from the first residuals and $p^2$ from the last gives the new list at level $j-1$. Thus on $[0,W/p)$ we can take
\[
                         U_{j-1}\ll m^{(g-1)(p-1)}U_j .
\]
Only the fixed number $c_0$ of such operations is needed.

At level zero set $W_0=U/p^{c_0}$ and again use $V_u$ for the steps. Outside a common subset of length at most $gU_0$ in $[0,W_0)$ the first relations reduce to
\begin{equation}\label{nil}
                    \overline{V_u}(t/p)=\overline{V_{u^p}}(t)
                             \quad\text{for every }u\in\Ord .
\end{equation}
To pass from basis elements to all $u$, use additivity of the $p$th power modulo $p\Ord$ and the fact that scalars in $\F_p$ are fixed by Frobenius. The map on values respects reduction because it is $\Z_{(p)}$-linear.

Apply \eqref{nil} at $t,t/p,\ldots,t/p^{l-1}$. The exceptional lengths on pulling back are at most $g(1+p+\cdots+p^{l-1})U_0$. Equation \eqref{pair} implies that $V_\pi$ and $V_\tau$ are each divisible by $p$ except on length $O(U_0)$ on $[0,W_0/p^l)$. Set the exceptional values of each to zero. Every jump of each modified step is divisible by $p$, so their step product is everywhere divisible by $p^2$. But the original product agrees with $pe_0$ except on length at most $U_0$ by the last relation of \eqref{reslist}. The product difference estimate now forces
\[
                          W_0/p^l\ll m^{g-1}U_0 .
\]
Combining this with \eqref{ramres}, \eqref{initram} and the $c_0$ division bounds gives
\[
     T\le C'^{\,s+1} Lm^{g+A_p s+p(g-1)-g+c_0(g-1)(p-1)+g-1}
         =C'^{\,s+1} Lm^{E(s)}
\]
after increasing $C'$ to absorb $q^s$ and fixed factors. Taking the $E(s)$th root absorbs $C'^{(s+1)/E(s)}$ uniformly in $s$ and proves \eqref{ramsup}.
\end{proof}

\section{Smaller variances under ramification}\label{ramapp}

Return to \eqref{source} and \eqref{orbit}, now with $d=1$. Take a real algebraic irrational $\alpha$ satisfying \eqref{ramhyp}. A fixed mode in the dependent case uses only the integers $D=c^r h_{i_*1}$, a finite list. Since $p\nmid b$ and $c^Q=b^P$, we have $p\nmid c$. Thus \eqref{ramdistance} has the same exponent for all relevant residues.

\begin{theorem}\label{smallervar}
Under \eqref{net} and \eqref{ramhyp}, assume that for every $\theta>0$ one has $v_j\gg_\theta j^{-\theta}$ eventually. Then \eqref{fixedweyl} holds almost surely for every fixed nonzero mode and every $\eps>0$, and the orbits are jointly uniformly distributed, uniformly over $Y$.

More precisely, suppose just $v_j\gg j^{-\theta}$ eventually for a fixed $\theta\ge0$. Fix an integer $u\ge0$ and $0<\eta<1$ such that
\[
            \tau=\max\{\eta+D(b,\eta)\theta,\ \theta E(u)\}
                         <1-\kappa .
\]
Then for every nonzero fixed mode with $v_p(h_{i_*1})\le u$, almost surely
\[
                  \sup_{y\in Y}|S_M(h,y)|
                       \ll_{h,\eps} M^{(1+\kappa+\tau)/2+\eps}.
\]
\end{theorem}

\begin{proof}
First prove the quantitative assertion. With an independent leading base, use \eqref{indblock} under \eqref{powvar}. With a dependent leading base choose $\lambda$ strictly between $\theta E(u)$ and $1-\kappa$, arbitrarily close to $\theta E(u)$. At $T=\floor{N^\lambda}$ the count in \eqref{ramdistance} is $\gg_h N^{\lambda/E(u)}$ for the needed multipliers. This exceeds $\ceil{N^\theta(\log N)^3}+1$ eventually. Use \eqref{depblock} and take $\lambda-\theta E(u)$ and $\zeta$ sufficiently small in terms of $\eps$. Dyadic summation proves the estimate.

Under the first hypothesis, fix the mode and take $u$ large enough for its last nonzero entry. First choose $\eta$ small, then $\theta>0$ sufficiently small for both terms defining $\tau$ to be arbitrarily small. The countable intersections used in Section~\ref{assembly} prove \eqref{fixedweyl}, and Weyl's criterion gives the conclusion.
\end{proof}

\begin{cor}
Under the quantitative hypothesis of Theorem~\ref{smallervar}, almost surely every weak limit on $\T^s$ of empirical measures, even with a translation $y_M\in Y$ varying with $M$, is invariant under translation by $1/p^{u+1}$ in the last coordinate. For $s=1$ any such limit assigns every half-open interval a mass differing from its length by at most $1/p^{u+1}$.
\end{cor}

\begin{proof}
If the last entry of a mode is not divisible by $p^{u+1}$, its Fourier coefficient vanishes in every limit by Theorem~\ref{smallervar}. For all remaining modes the stated translation multiplies the coefficient by one. Uniqueness of measures from their Fourier coefficients proves invariance. In one dimension average the indicator of an interval over the $p^{u+1}$ equally spaced translates. At every point the average differs from the length of the interval by at most $1/p^{u+1}$. Integrating gives the assertion.
\end{proof}

\begin{example}
Take $b=2$, $\alpha=\sqrt3$ and $p=3$. Here $\Ord_K=\Z[\sqrt3]$ and the ideal generated by $3$ is the square of the prime ideal generated by $\sqrt3$, with quotient field of size three for the latter ideal. We may take $c_0=0$, $g=2$, $q=3$ and $E(s)=4+2s$. Thus the hypothesis of the first part of Theorem~\ref{smallervar} allows
\[
                        p_j=\exp(-\sqrt{\log(j+1)}).
\]
These probabilities tend to zero faster than any fixed inverse power of $\log j$. The argument gives absolute normality and joint equidistribution in arbitrary finite lists of distinct bases by countable intersection. For a fixed positive power decay, the restriction on the valuation of the mode remains relevant. The estimate for a single $u$ gives only the stated translation symmetry in general.
\end{example}

\section{Sparsity, word complexity and simultaneous relations}\label{effects}

\subsection{How sparse is the input?}

Let $A(N)=\sum_{j=1}^N\xi_j$. Almost surely
\begin{equation}\label{frequency}
                    A(N)=\sum_{j\le N}p_j+O(N^{3/4}).
\end{equation}
Indeed the centered summands are bounded martingale differences. Apply Lemma~\ref{tail} with $l=N$, $u=N^{1/4}$, and sum the resulting probabilities over integers $N$. In particular $A(N)=o(N)$ when $p_j\to0$. In this case, outside a null set, the digits in \eqref{source} agree with the convention on terminating expansions.

For $p_j\to0$, every fixed $k$ consecutive base-$b$ digits beginning at position $n+1$ are all zero outside a set of times of density zero. Among the first $N$ starting positions those intersecting a one number at most $k A(N+k)$. As $k$ can be arbitrarily large, the empirical measures of $\{b^n X\}$ converge to the point mass at zero. In particular a rational dilation $a/q$ with $q>0$ cannot in general replace an irrational algebraic dilation in Theorem~\ref{main}. In fact for any fixed integers $a,q$, $q>0$, the frequency $q$ of the base-$b$ orbit of $(a/q)X$ gives
\[
          \frac1M\sum_{n<M}\ee(q b^n(a/q)X)\longrightarrow1 .
\]
More generally if a nonzero integer row $\ell$ has $\ell\cdot\alpha\in\Q$, the same argument after clearing a denominator shows failure of joint uniform distribution for $y=0$ with target base $b$. This verifies the necessity of independence with $1$ for a theorem covering all bases and all inputs in the class. For independent target bases, rational dependence among the coordinates of $\alpha$ alone gives a phase identically zero at $y=0$.

\begin{prop}
If $p_j\to0$, the law of $X$ gives full measure to a set of Hausdorff dimension zero. If \eqref{logvar} also holds, every finite word on $\{0,1\}$ occurs infinitely often almost surely and the law has no atoms.
\end{prop}

\begin{proof}
Take the set of numbers admitting a representation \eqref{source} with $A(N)/N\to0$. Fix $0<\beta<1/2$. It is contained in a countable union, over $N_0$, of the sets satisfying $A(N)\le\beta N$ for all $N\ge N_0$. At any such $N$ each set can be covered by at most
\[
             \sum_{j\le\beta N}\binom Nj\le \exp(NH(\beta)),
 \qquad H(\beta)=-\beta\log\beta-(1-\beta)\log(1-\beta)
\]
intervals of length $b^{-N}$. To see the bound, use weights $\beta^j(1-\beta)^{N-j}$, each at least $\exp(-NH(\beta))$ in this range, in the binomial formula. Hence the Hausdorff dimension is at most $H(\beta)/\log b$. Let $\beta$ decrease to zero.

Under \eqref{logvar}, both $p_j$ and $1-p_j$ are at least $a_0(\log(j+2))^{-B}$ eventually. For a fixed binary word of length $k$ look at disjoint successive blocks of length $k$. The events of matching the word are independent and their probabilities have divergent sum by this lower bound. The second Borel--Cantelli lemma gives infinitely many matches. Intersect over the countably many words.

Finally the probability of any prescribed prefix of length $N$ is bounded above by
\[
                  \prod_{j\le N}(1-\min(p_j,1-p_j))
                     \le\exp\left(-\sum_{j\le N}v_j\right),
\]
which tends to zero. Each real value has at most two digit expansions. This excludes atoms.
\end{proof}

Thus, when $b=2$, an input can have every binary word of length $k$ for every $k$ while the word $0^k$ has frequency one. These facts distinguish the complexity of the set of occurring words from the frequencies and from the dimension of a full-measure set. In the example from the introduction the set of inputs giving all the conclusions of Corollary~\ref{simul} contains uncountably many numbers with zero density of ones, since it has probability one under a non-atomic law.

\subsection{Normal linear combinations}

The vector theorem allows a countable family of simultaneous conclusions that need no new probability estimates. Suppose $1,\alpha_1,\ldots,\alpha_d$ are algebraic numbers linearly independent over $\Q$ and take an integer matrix $U$ of size $r\times d$ of rank $r$. Then
\[
           \big(\{c_i^n (U(\alpha X+y))_k\}\big)_{i,k}
\]
is jointly uniformly distributed on the event of Theorem~\ref{main}, for every such $U$. In a Fourier mode the new row $h_i$ acts on the original coordinates by $h_iU$. A nonzero row remains nonzero. Equivalently the torus map defined by $U$ preserves normalized Haar measure in the sense of pushforward. The argument also gives the same fixed-mode estimate with a constant depending on $U$. A repeated row would make the conclusion impossible, as the image would then be contained in a proper subtorus.

A concrete instance is the pair $(\sqrt2 X+\sqrt3 X,\sqrt2 X-\sqrt3 X)$. The determinant of the integer transformation has absolute value two. Unimodularity is unnecessary because only survival of nonzero integer modes is used.

\section{Examples and limits of the hypotheses}\label{examples}

\subsection{An irrational dilation that preserves concentration}

The varying digit law permits an irrational multiplier with quite different behavior from the conclusion in Corollary~\ref{simul}. The following argument quantifies a simple obstruction using the support of the ordinary product before carrying.

\begin{prop}\label{thin}
Let $L\subseteq\N_{\ge1}$ have counting function $L(N)=\#(L\cap[1,N])$ and let $\gamma=\sum_{k\in L}b^{-k}$. If the realized input satisfies
\[
                         A(2N)L(2N)=o(N),
\]
then the empirical measures of $\{b^n\gamma X\}$ converge on the circle to the point mass at zero.
\end{prop}

\begin{proof}
Expand $\gamma X$ as a nonnegative convergent sum of terms $b^{-j-k}$ indexed by $\xi_j=1$ and $k\in L$. Terms with $j+k\le n$ contribute integers after multiplication by $b^n$. Therefore
\[
 \sum_{0\le n<N}\dd{b^n\gamma X}
 \le\sum_{\substack{j\ge1,\ \xi_j=1\\ k\in L}}
             \ \sum_{0\le n<\min(N,j+k)} b^{n-j-k}.
\]
Each pair with $j+k\le2N$ contributes at most $1/(b-1)$. There are at most $A(2N)L(2N)$ such pairs. For $l=j+k>2N$ the total contribution is at most
\[
                   \frac{1}{b-1}\sum_{l>2N}l b^{N-l}
                       \ll_b N b^{-N}.
\]
Divide by $N$ and bound the fraction of times outside any fixed neighborhood of zero by the mean distance divided by its radius. This proves the claim without having to control carries.
\end{proof}

For the initial example $p_j=(\log(j+2))^{-10}$, splitting the sum of the $p_j$ at $\sqrt N$ in \eqref{frequency} gives $A(N)\ll N/(\log N)^{10}$ almost surely. Take
\[
                       L=\{2^{2^m}:m\ge1\}.
\]
Then $\gamma$ is irrational since its digit sequence has infinitely many ones and unbounded gaps between them. Also $L(2N)=O(\log\log(3N))$. Proposition~\ref{thin} shows failure of base-$b$ normality for this fixed irrational multiplier. The same sample almost surely has joint uniform distribution for $\gamma X$ in every finite list of distinct bases independent of $b$, by Theorem~\ref{indep}. The contrast occurs for a fixed choice of multiplier before the input is observed.

\subsection{An uncountable family of translations}

Consider, for fixed $d$, translations in $Y_0^d$ with
\[
                   Y_0=\left\{\sum_{m\ge1} a_m 2^{-2^m}:
                                          a_m\in\{0,1\}\right\}.
\]
The first differing digit dominates the subsequent tail, so this is an uncountable set in each coordinate. Truncation after $m$ terms in each coordinate gives $2^{dm}$ centers and radius at most $2^{1-2^{m+1}}$. Taking the least $m$ for which this radius is at most $r$ gives $\log\mathcal N(Y_0^d,r)=O_d(\log\log(1/r))$ for small $r$. Thus \eqref{net} holds for every positive $\kappa<1$. Intersect the events for $\kappa=1/l$, $l\ge2$. Almost surely for each fixed nonzero mode and $\eps>0$ the Weyl sum in Theorem~\ref{main} is $O_{h,\eps}(M^{1/2+\eps})$ uniformly over this uncountable translation family. For discrepancy one can take any one fixed admissible $\kappa$.

\subsection{Example with two distinct growth rates}

Take $b=10$, $d=1$, $\alpha=\sqrt2$ and $c_1=3$, $c_2=100$. For the mode $(7,-1)$ the coefficient is $7\sqrt2\,3^n-\sqrt2\,100^n$. At the index $k_n=2n$ the second term becomes $-\sqrt2$ after rescaling. The first becomes exponentially small. Thus it is the \emph{fixed} expansion of $\sqrt2$ which supplies significant positions. For $(7,0)$ the relevant normalization instead involves the fractional parts of $\log_{10}(7\sqrt2)+n\log_{10}3$. The proof requires many useful digits of the moving mantissa rather than the frequency of a single leading digit. Theorem~\ref{leading} handles the shorter initial windows for most of these times and charges the remaining times at larger scales.

In this scalar algebraic example $g=2$ and $\rho=1/2$. With $B=10$ and a single translation the explicit discrepancy exponent in Theorem~\ref{main} is $1/2176000$. The small exponent reflects the conservative uniform height and prime budgets. If we retain only the base three orbit, \eqref{indepD} gives $O_\eps(M^{-1/2+\eps})$. The two estimates illustrate the cost of asking for simultaneous control of many modes whose coefficients involve a dependent base.

\subsection{Scope}

The simultaneous statements depend on the common set of bases and the prescribed translation family, with countable intersections allowed. The near square-root bound for fixed algebraic modes does not itself give a near square-root discrepancy estimate in dependent bases. A stronger uniform prefix estimate is one possible way of improving that result. Another question is whether a fixed negative power of the position can replace the inverse logarithmic variance hypothesis for general algebraic multipliers. Even the ramification argument loses strength as the valuation of the mode grows. None of the estimates gives digit frequencies for the original fixed algebraic irrational.

\end{document}